\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=0.925in]{geometry}
\usepackage{titling}
\posttitle{\par\end{center}\vskip 0.2em}
\predate{}
\postdate{}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,pdftitle={Sorting X+Y in O(n squared log log n) Time},pdfauthor={Or Zamir}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}

\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\pref}{\operatorname{pref}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\title{Sorting $X+Y$ in $O(n^2\log\log n)$ Time}
\author{A note by Or Zamir (Tel Aviv University)\\[2pt]{\normalsize\itshape Written with ChatGPT}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give a randomized algorithm for sorting the $n^2$ pairwise sums of two lists of $n$ real numbers each in $O(n^2\log\log n)$ time, both in expectation and with high probability. The only access to the input is by comparing two sums of a constant number of input elements, possibly with repetitions. All auxiliary computation is done on a randomized word RAM with $O(\log n)$-bit words.
\end{abstract}

\begin{quote}
\small
\noindent\rule{\linewidth}{0.3pt}\par\vspace{3pt}
\noindent\textbf{About this note.} The author suggested the initial direction (inspired by the selection in~$X+Y$ from our previous work~\cite{KKZZ19}) and directed the work, while OpenAI's ChatGPT developed the vast majority of the proposed solution and did most of the writing. 
This note is not intended for publication.
\end{quote}

\section{Introduction}

In the $X+Y$ sorting problem we are given two lists of real numbers $X=(x_1,\ldots,x_n)$ and $Y=(y_1,\ldots,y_n)$ and are asked to sort the $n^2$ sums $x_i+y_j$, for $i,j\in[n]$. That is, we want to output the pairs $(i,j)\in[n]^2$ in nondecreasing order of $x_i+y_j$. Clearly, this can be done in $O(n^2\log n)$ time.

Already in 1976, Fredman~\cite{Fre76}, who attributes the problem to Berlekamp, showed that $O(n^2)$ comparisons between elements of $X+Y$ suffice to sort $X+Y$. The time spent on deciding which comparisons to perform, however, may be exponential in $n$. Lambert~\cite{Lam92} and Steiger and Streinu~\cite{SS95} gave algorithms that perform $O(n^2)$ such comparisons and run in $O(n^2\log n)$ time. The question of whether $X+Y$ can be sorted in $o(n^2\log n)$ time appears, e.g., as Problem~41 in the Open Problems Project~\cite{TOPP}.

Kane, Lovett and Moran~\cite[Theorem~1.2]{KLM19} showed that if, in addition to comparing two elements of $X+Y$, we are allowed to compare two \emph{differences} of elements of $X+Y$, then even $O(n\log^2 n)$ comparisons suffice. Note that comparing $a-b$ with $c-d$, for $a,b,c,d\in X+Y$, is equivalent to comparing $a+d$ with $b+c$, i.e., to comparing two sums of four input elements each.

We give the following bound on the \emph{running time} of a uniform algorithm for sorting $X+Y$.

\begin{theorem}\label{thm:main}
There is a Las Vegas algorithm for sorting $X+Y$ in $O(n^2\log\log n)$ time, both in expectation and with probability $1-O(n^{-5})$. The only access to the input is by comparing two sums of at most $C$ input elements each, possibly with repetitions, for a universal constant $C$. All other computation is done on a randomized word RAM with $O(\log n)$-bit words.
\end{theorem}

All but $O(n\log n)$ of the comparisons we perform are of the two types used by Kane, Lovett and Moran~\cite{KLM19}. A comparison is specified by the indices of the summands and takes constant time. We learn only which of the two sums is larger, or that they are equal. If the inputs are rationals with $O(\log n)$-bit numerators and denominators, each comparison can be implemented in constant time on the word RAM by clearing a constant number of denominators. 
For the auxiliary work, we use the standard operations on words of size~$O(\log n)$, including multiplication, division and shifts. The only source of randomness is the generation of random words.

Throughout the note logarithms are to base two and $\widetilde O$ hides factors polynomial in $\log n$.

\newpage
\section{Overview of the Algorithm}\label{sec:soft}

Consider the following standard way of sorting $N:=n^2$ elements. We first take a uniformly random sample $S$ of the elements and sort it. We then partition the remaining elements into $|S|+1$ buckets, according to the two consecutive elements of $S$ between which they lie (adding $-\infty$ and $+\infty$ as the two extreme elements). Finally, we sort the elements of each bucket separately. For simplicity, assume that all elements are distinct.

Suppose, for example, that we sample $N/\log n$ elements. Sorting the sample takes $O(N)$ time. With high probability each bucket contains $O(\log^2 n)$ elements, as the probability that the sample misses any given $10\log^2 n$ consecutive elements in the sorted order is at most $n^{-10}$. Thus, sorting all the buckets takes $O(N\log\log n)$ time.

How much can we gain by choosing the size of the sample more carefully? Suppose we charge $m\log m$ for sorting $m$ elements, both for the sample and for each of the buckets, and are given the partition into buckets for free. By convexity, it is best if all buckets are of the same size. For a sample of size $N/u$ we would then pay, up to constant factors,
\[
                     \frac{N}{u}\log\frac{N}{u}+N\log u.
\]
This is minimized for $u=\Theta(\log n)$. Thus, the best bound we can hope to obtain this way is $\Theta(N\log\log n)$.

\subsection{Approximate partitioning}

The problem is, of course, that we still have to partition the elements into buckets. Finding the bucket of an element amounts to finding its rank in the sorted sample. Performing a binary search for each of the remaining elements would take $O(N\log n)$ time, which is what we started with.

Suppose now that for each of the remaining elements we are given its rank in the sample up to an additive error of, say, $\log^2 n$. We can then find its exact rank by performing a binary search on only $O(\log^2 n)$ elements of the sample, in $O(\log\log n)$ time. Clearly, the same holds for any polylogarithmic additive error.

Observe that we can afford to be \emph{arbitrarily} wrong for $N/\log n$ of the elements, even if we do not know which elements these are. Indeed, we can always check whether we found the correct bucket by comparing the element to the two elements of $S$ delimiting the bucket. If we failed, we simply perform a binary search in the entire sample. The total time spent on all such searches is $O(N)$. We can also afford to have a constant number of estimates for the rank of each element, only one of which has to be good, as we can try all of them.

The motivation for considering such a \emph{soft} version of the partitioning problem comes from the selection algorithms of Kaplan, Kozma, Zamir and Zwick~\cite{KKZZ19}. To find the $k$ smallest elements of a binary min-heap, for example, they use a soft heap to find $O(k)$ elements containing all the $k$ smallest ones. A standard selection algorithm then suffices. Here, it suffices to find a short interval of the sample in which to perform a binary search. We can even afford to miss the correct interval occasionally.

In the rest of the paper we show how to solve the approximate partitioning problem for $X+Y$ in $O(n^2\log\log n)$ time. We use a somewhat smaller sample, of size roughly $N/\log^8 n$, so that we can spend more time per sampled element. The sizes of the buckets are still polylogarithmic with high probability.

\subsection{Replacing the input numbers by integers}

Had the $x_i$'s and $y_j$'s been $O(\log n)$-bit integers, and had we been given access to their bits, we could have simply sorted all the sums in $O(n^2)$ time using radix sort. Can we use the comparisons we perform on the sample to find two lists of integers $A$ and $B$ for which the order of the $A_i+B_j$'s is the same as that of the $x_i+y_j$'s?

As we only need an approximate partition, the two orders need not agree everywhere. To see this, view each sum as a pair $(i,j)$. Suppose that for $(i,j)$ outside the sample we can find a sampled pair $(i',j')$ such that $A_{i'}+B_{j'}$ is among the $b$ predecessors or the $b$ successors of $A_i+B_j$ in $A+B$. If the two orders agree, the position of $x_{i'}+y_{j'}$ in the sorted sample gives us the rank of $x_i+y_j$ in the sample up to an additive error of $b$.

Suppose now that the two orders agree after deleting the same $r$ pairs from both. Moving a single element from the beginning of a list to its end changes the ranks of \emph{all} elements. It changes the list of $b$ predecessors or $b$ successors of only $O(b)$ elements. We can get from one order to the other by moving only the $r$ deleted pairs. Thus the same estimate works for all but $O(rb)$ pairs. We can afford to take $b$ polylogarithmic in $n$ as long as $rb=O(N/\log n)$.

How can we find $A$ and $B$? Each comparison $x_i+y_j>x_{i'}+y_{j'}$ between sampled sums gives us a linear inequality
\[
                          A_i+B_j>A_{i'}+B_{j'}.
\]
Why should comparisons between sampled sums tell us anything about the other sums? If we have to delete many pairs to make the two orders agree, then there are many disjoint pairs of sums appearing in opposite orders. We expect both elements of many of these pairs to be sampled. There are only $n^{O(n)}$ possible orders of $A+B$, so we can make this argument simultaneously for all of them.

It is tempting to use just the inequalities corresponding to consecutive elements of the sorted sample. Unfortunately, exchanging the first and second halves of the sample violates only one such inequality. In Section~\ref{sec:sample} we choose $O(|S|)$ comparisons, some between elements far apart in the sorted sample, so that satisfying almost all the corresponding inequalities suffices.

\subsection{Finding the integers}

Over the reals the system is clearly feasible, as we can take $A=X$ and $B=Y$. How can we find an integer solution satisfying almost all the inequalities in $O(n^2)$ time? Using weighted least squares we can handle systems with slightly more than $\sqrt n$ variables and inequalities within this time bound. Once we reduce the number of variables, we can easily reduce the number of inequalities by sampling, as we are allowed to violate a small fraction of them.

Suppose we choose about $\sqrt n$ elements of each input list. There are about $n$ sums of two chosen elements. Consider a comparison $x_i+y_j>x_{i'}+y_{j'}$ in which both $x_i$ and $y_j$ were chosen. Denoting the difference between the two sums by $d$, we have
\[
                         x_{i'}+y_{j'}=x_i+y_j-d.
\]
Thus, if we keep variables for the chosen elements and for $d$, we get an expression for $x_{i'}+y_{j'}$. Two such expressions, for $x_{i'}+y_{j'}$ and $x_{i'}+y_{j''}$, give us an expression for $y_{j'}-y_{j''}$. In Section~\ref{sec:forest} we use a forest to obtain consistent expressions for the input elements which suffice for almost all the comparisons.

What have we gained? We may have introduced $\Theta(n)$ new variables for the differences, which we call \emph{gaps}. The point is that we can also compare two gaps, as in~\cite{KLM19}. We process the comparisons in increasing order of their gaps, using a gap $d$ only in comparisons whose gap is at least $d$. Thus, even if $d$ is very large, we can afford a small \emph{relative} error in it. For example, if we use at most $n^4$ gaps in a comparison with gap $d$, counting multiplicities, a relative error of $1/n^5$ in each changes their sum by at most $d/n$.

Suppose, for simplicity, that all gaps are in $[1,2)$. To approximate a gap to within $1/n^5$, it suffices to keep five digits after the point in base $n$. In base $\ceil{n^{1/500}}$ we need many more digits, but still only a constant number. Now we can afford a separate variable for each possible digit in each possible position, as their total number is much smaller than $\sqrt n$. Of course, we cannot read even a single digit of a gap. In Section~\ref{sec:fit} we obtain the same effect using only comparisons.

The ratio between the largest and smallest gaps can, of course, be arbitrarily large. We would like to divide the gaps into groups according to their sizes and solve a separate system for each group. A sufficiently small gap can be ignored in a comparison with a much larger gap. We can afford to give up on the comparisons too close to the boundaries between groups.

There is still a problem. A chosen input element may appear in comparisons with both small and large gaps. Suppose, for example, that after the substitutions made using the forest, a comparison with gap $d$ involves $x_1-x_2$ and a sum of gaps of size at most $d$. Then $x_1-x_2$ must be small compared with $d$, up to a polynomial factor, even though $x_1$ and $x_2$ may be arbitrarily large. We would thus like to use $x_1-x_2$ as a variable. More generally, we take the linear combinations of chosen elements appearing in the comparisons, in increasing order of their gaps, and keep each one which is linearly independent of its predecessors. Now \emph{every} variable has a gap associated with it.

The new coefficients may be large. We show how to choose the boundaries between groups so that a term which we omit is small even after multiplication by its coefficient. Having solved the systems separately, we multiply the solution of each successive system by a power of two large enough to make the contribution of all preceding systems negligible. A determinant argument shows that even the last solution need only be shifted by $O(n\log n)$ bits.

\subsection{Partitioning the sums of integers}

We obtain $2n$ integers of $O(n\log n)$ bits each. We can afford to write down all $2n$ integers in $O(n^2)$ time, as each fits in $O(n)$ words. Writing down all their $n^2$ sums, however, may take $\Theta(n^3)$ time. In Section~\ref{sec:search} we show how to preprocess $A$ and $B$ in $O(n^2)$ time so that we can read any bit of any sum in constant time. Which bits should we read?

Suppose, for example, that $A_i+B_j$ starts with $1010$ and that some sum among the next $b$ sums starts with $1011$. If there is a sampled sum between the two, then either the last sampled sum starting with $1010$ or the first sampled sum starting with $1011$ is between them. Thus, it suffices to know that the two sums first differ in their fourth bit. In particular, we need not find the second sum.

It is convenient to consider the \emph{scale} of a pair of sums, i.e., the logarithm of the absolute value of their difference, rounded down. Even consecutive integers, e.g., $0111$ and $1000$, may differ in their first bit. We show, however, that if we also consider a second representation obtained by adding the same integer to all sums, then the scale gives us three possible positions, one of which is correct in one of the representations.

Why should there be a short list of possible scales? Consider a matching of many of the entries of the matrix $A+B$, matching each entry to an entry close to it in the sorted order. Color both endpoints of each edge by its scale. We show that some color must occur often in some row or column.

To see the idea, consider first a graph whose vertices are assigned integers. If the edges incident to each vertex have distinct scales, then the average degree is at most logarithmic in the number of vertices, as is easily seen by splitting at the median and recursing. Applying this observation to a matching gives us nothing.

For a positive integer $r$, consider instead the $n^{2r}$ ways of choosing an ordered list of $r$ rows and an ordered list of $r$ columns, with repetitions. Assign to each choice the sum of the $2r$ chosen integers. Each of the $r^2$ entries at the intersections of the chosen rows and columns gives us a possible edge. If $(i,j)$ is matched to $(i',j')$, replace the occurrence of $i$ by $i'$ and that of $j$ by $j'$. The sum changes by precisely $A_{i'}+B_{j'}-A_i-B_j$. In particular, the scale of the edge is preserved.

If no color occurs often in any row or column, we can keep at least half the edges so that the scales at each vertex are all distinct. The average degree before discarding edges is $r^2$ times the average degree of the matching on the $N$ entries, while the logarithm of the number of vertices increased by only a factor of $r$. In fact, if no color appears more than $n/(4r^2)$ times in any row or column, we get an upper bound of $O(N\log n/r)$ on the size of the matching.

For each row and each column we thus record the scales that occur frequently among pairs of nearby sampled sums. If many entries had no suitable scale in either list, we could match many of them to one another within short intervals of the sorted order. We show that enough of these pairs would also occur in the sample to contradict the above bound. We show how to search the two lists in $O(\log\log n)$ time.

\section{Approximating the order of \texorpdfstring{$X+Y$}{X+Y} using a sample}\label{sec:sample}

We refer to a pair $e=(i,j)\in[n]^2$ as an \emph{entry} and denote $s_e:=x_i+y_j$. The order of the $N=n^2$ entries according to $s_e$, breaking ties lexicographically, is called the \emph{true order}. We assume throughout that $n$ is sufficiently large, as otherwise we can simply use comparison sorting.

Let $\ell:=\ceil{\log(2n)}$ and $L:=\ell^2$. We use a sample of size roughly $N/L^4$ and would like to find two lists $A$ and $B$ for which the order of $A+B$ agrees with the true order after deleting at most $N/L^{10}$ entries. We chose the exponent $10$ so that we can afford an error of $L^6$ in rank, as $(N/L^{10})\cdot L^6=N/L^4$. Any larger fixed power of $\ell$ can be used for $L$ as well.

Let $\lambda:=L^{-4}$. We choose a uniformly random subset $S$ of $\floor{(N+1)\lambda}$ entries and sort it according to the true order. This takes $O(|S|\log n)$ time. To generate $S$ we repeatedly draw a uniform entry, discarding repetitions using a balanced search tree. We stop and sort the input directly if $4|S|$ draws do not suffice. This happens with probability $O(n^{-10})$, as each draw succeeds with probability at least $1-\lambda$. A uniform index can be drawn by rejection from a range whose size is the next power of two. We allow $100\ell$ trials per index and revert to comparison sorting if they all fail. The probability that this happens in any of the polynomially many draws used below is $O(n^{-10})$.

In analyzing the sample we can equivalently sample each entry independently with probability $\lambda$ and condition on the size of the sample. As $\floor{(N+1)\lambda}$ is a mode of the corresponding binomial distribution, this increases any failure probability by a factor of at most $N+1$. In particular, with probability $1-O(n^{-10})$, every $L^5-1$ consecutive entries in the true order contain a sampled entry and every $L^6$ consecutive entries contain at most $3L^2$ sampled entries. Indeed, before conditioning, the probability of missing a given interval of the first type is at most $e^{-L/2}$ and the expected number of sampled entries in an interval of the second type is $L^2$. Both bounds now follow by Chernoff bounds and a union bound.

\subsection{From the order of the sample to the order of all sums}

Suppose first that we found $A$ and $B$ for which the two orders agree on $S$. We claim that in this case they must agree on almost all of $X+Y$. Indeed, if the two orders differ on many disjoint pairs of entries, we expect both entries of at least one such pair to be sampled. The only difficulty in applying this argument is that $A$ and $B$ are themselves chosen as a function of $S$.

We use the following simple lemma, which we will also apply in Section~\ref{sec:search}. Note that the vertices of the graphs in the lemma are entries, i.e., pairs $(i,j)$. In particular, different edges of a matching may use the same row or column.

\begin{lemma}\label{lem:sample}
Fix a family of at most $2^{\widetilde O(n)}$ graphs on the $N$ entries. Let $m=N/\polylog n$. With probability $1-O(n^{-10})$, simultaneously for all graphs in the family, if a graph contains a matching of size at least $m$, its restriction to $S$ contains a matching of size at least $m\lambda^2/2$.
\end{lemma}
\begin{proof}
Fix one such matching in each graph containing one. Before conditioning, each edge survives with probability $\lambda^2$, independently of the other edges of the matching. The probability of retaining fewer than $m\lambda^2/2$ edges is at most $\exp(-m\lambda^2/8)$. The claim follows by a union bound and conditioning, as $m\lambda^2=n^2/\polylog n$.
\end{proof}

Consider the graph whose edges are the inversions between the true order and the order of $A+B$, breaking ties also in the latter order lexicographically. The order of $A+B$ is determined by the signs of at most $N^2$ linear forms in $2n$ variables, so there are at most $n^{O(n)}$ graphs. We use here the standard bound of $\sum_{i=0}^d2^i\binom hi$ on the number of sign patterns, including zeros, of $h$ affine functions in $d$ variables. Indeed, adding a hyperplane increases the number of faces by at most twice the number induced on that hyperplane by the preceding ones, giving the bound by induction.

We would like the two orders to agree after deleting at most $N/L^{10}$ entries. If they do not, the inversion graph has a matching of size at least $N/(2L^{10})$, as deleting the endpoints of any maximal matching eliminates all inversions. By Lemma~\ref{lem:sample}, even on $S$ there are then at least
\[
                       \frac{N}{4L^{18}}
\]
disjoint inverted pairs.

\subsection{Allowing some of the comparisons to be violated}

To guarantee that the orders agree on $S$ it suffices to compare consecutive elements of the sorted sample. Unfortunately, even if only one of these comparisons is violated, the two orders may be very different. For example, exchanging the first and second halves of the sorted sample violates only the middle comparison. We thus also compare elements which are far apart in the sorted sample.

For each position $i$ in the sorted sample we independently choose $j$ uniformly from $\{0,\ldots,\ceil{\log |S|}\}$ and compare the element at position $i$ to a uniformly chosen element among the next $2^j$ positions. If the chosen position is past the end of the sample we omit the comparison. 

Throughout the proof we use $H:=\ceil{n^\delta}$, where $\delta$ is a sufficiently small positive constant. For concreteness one can take $\delta=1/1000$. All our bounds hold for any fixed rational $0<\delta\le 1/1000$. We use the fact that $H$ grows faster than any fixed power of $\log n$. For fixed rational $\delta$ we can compute $H$ by binary search using only $O(\log n)$-bit integers.

\begin{claim}\label{cl:enforce}
With probability $1-O(n^{-9})$, every two lists $A,B$ satisfying all but $N/\sqrt H$ of the chosen comparisons give the true order after deleting at most $N/L^{10}$ entries.
\end{claim}
\begin{proof}
Fix an order of $A+B$ and assign to each inversion in the sample a weight of $1/d$, where $d$ is the distance between the two inverted entries in the sorted sample. The probability that we compare these two entries is $\Omega(1/(d\log n))$, as can be seen by considering the choice $j=\ceil{\log d}$. It thus suffices to lower bound the total weight of the inversions.

Consider a matching of $m$ inverted pairs. For each matched pair at distance $d$, each of the $d-1$ entries in between forms an inversion with at least one endpoint. Including the pair itself we get at least $d$ inversions of weight at least $1/d$ each. We counted each inversion at most twice, once per endpoint. Thus the total weight is at least $m/2$.

For any order requiring more than $N/L^{10}$ deletions, we can take $m\ge N/(4L^{18})$ by the preceding argument. The expected number of inverted comparisons is $\Omega(m/\log n)$, which is $\omega(N/\sqrt H)$ as $L^{18}\log n=o(\sqrt H)$. The choices for the different starting positions are independent, so a Chernoff bound and a union bound over the $n^{O(n)}$ orders suffice.
\end{proof}

With this choice of comparisons, each position is chosen as a second endpoint at most $O(\log n)$ times with probability $1-O(n^{-10})$. Indeed, for any fixed $j$ there are at most $2^j$ possible starting positions, and each hits it with probability $2^{-j}$ conditional on choosing $j$. Averaging over $j$ gives expectation at most one. The claim follows by a Chernoff bound and a union bound. By greedily assigning to each edge a color that was not used at either of its endpoints, we can thus partition the $M\le |S|$ comparisons into $O(\log n)$ matchings in $O(|S|\log n)$ time.

It will be convenient to assume from now on that all sums are distinct. To this end, add $(i-1)n\epsilon$ to $x_i$ and $j\epsilon$ to $y_j$, for an infinitesimal $\epsilon>0$. This is consistent with our lexicographic tie breaking. To compare two sums we first compare the unperturbed sums and only in case of equality compare the two integer coefficients of $\epsilon$. As there are only finitely many comparisons of the allowed form, for the analysis we may fix a sufficiently small positive real $\epsilon$. We continue to denote the perturbed lists by $X,Y$.

\section{Reducing the number of variables}\label{sec:forest}

We are given $M$ comparisons between elements of $X+Y$, partitioned into $O(\log n)$ matchings. We orient each comparison so that the larger element appears first, and order the comparisons according to the differences between the elements being compared. More precisely, we write the $t$-th comparison as $h_t(X,Y)>0$ and denote its \emph{gap} by
\[
            d_t:=h_t(X,Y)=x_i+y_j-x_{i'}-y_{j'},\qquad d_1\le\ldots\le d_M .
\]
Sorting the comparisons by their gaps takes $O(M\log n)$ time using comparisons between differences of elements of $X+Y$. We break ties arbitrarily and refer to the index $t$ of a comparison in this order as its \emph{time}. By Claim~\ref{cl:enforce} we can afford to violate $N/\sqrt{H}$ of the comparisons. We will in fact violate only $\widetilde O(N/H)$ of them.

The system $h_t(A,B)\ge 1$, for $t\in[M]$, is feasible, as is seen by multiplying all the input numbers by the same sufficiently large number. We only use this observation in the analysis. We would like to find an integer solution satisfying most of these inequalities in $O(n^2)$ time.

How small a system should we aim for? Given a feasible system of $m$ such inequalities in at most $m$ variables with word-sized integer coefficients, the algorithm of Appendix~\ref{sec:least} satisfies all but a $1/(2H)$ fraction of them in $\widetilde O(Hm^{3.9})$ time. We can thus afford slightly more than $\sqrt n$ variables and inequalities. It suffices to reduce the number of variables, as the following claim lets us sample the inequalities. We will use the fact that we can afford a few errors even in the sample.

\begin{claim}\label{cl:sample}
Given polynomially many linear inequalities in $q\ge1$ variables, choose $qH\ell^2$ of them independently and uniformly with repetitions. With probability $1-O(n^{-10})$, every assignment violating at most a $1/(2H)$ fraction of the sampled inequalities violates at most a $1/H$ fraction of all the inequalities.
\end{claim}
\begin{proof}
By the sign pattern bound of Section~\ref{sec:sample} there are only $n^{O(q)}$ possible sets of violated inequalities. For a fixed set containing more than a $1/H$ fraction of the inequalities, we expect to sample at least $q\ell^2$ of them. The probability of sampling at most $q\ell^2/2$ is at most $\exp(-q\ell^2/8)$ by a Chernoff bound. The claim follows by a union bound.
\end{proof}

\subsection{Expressing sums and differences using a forest}

We start by describing how to use expressions for some of the sums to obtain expressions for the input elements themselves. For example, an expression for $x_i+y_j$ gives us one for the difference of $x_i$ and $-y_j$. Thus, we can represent it by a labeled edge between $x_i$ and $-y_j$. By adding the labels along a path we get an expression for the difference between its endpoints.

There are two issues to take care of. The expressions used for different comparisons should be consistent, and an expression obtained using a gap $d_t$ should only be used at times $t$ and later. Keeping a forest and never changing an edge once it is inserted takes care of both.

We associate two vertices with each of the $2n$ input positions, one corresponding to the input element and one to its negation. We denote the value associated with a vertex $v$ by $a_v$ and the vertex of opposite sign by $\bar v$. We maintain a forest on these $4n$ vertices. An edge $(v,w)$ is labeled by an expression for $a_v-a_w$. We negate the label when traversing the edge in the opposite direction. In particular, the label of $(v,\bar w)$ is an expression for $a_v+a_w$. We consider edges for insertion in chronological order and insert an edge only if it connects two different components. Thus, once two vertices are connected we have an expression for their difference and the path giving this expression never changes.

Consider any partition of the four terms $x_i,y_j,-x_{i'},-y_{j'}$ of comparison $t$ into two pairs. Given an expression for the sum $a_v+a_w$ of one pair, we can add the edges $(v,\bar w)$ and $(w,\bar v)$ with this label. By subtracting the expression from $d_t$ we obtain the sum of the other pair and can similarly add the two edges corresponding to it. Here and below, when adding edges to a forest we ignore edges whose endpoints are already connected. We say that a comparison is \emph{good} if for some partition the endpoints of each of the four edges are connected by time $t$.

Give a root of each final tree potential zero and compute potentials $P_v$ along the edges so that $P_v-P_w$ is the label of $(v,w)$. For a positive copy $v$ use $P_v-P_{\bar v}$ as the expression for its input position. Indeed, the contribution of a pair to a good comparison is
\[
              (P_v-P_{\bar v})+(P_w-P_{\bar w})
                =(P_v-P_{\bar w})+(P_w-P_{\bar v}).
\]
Each difference on the right is a path sum available at time $t$, of value $a_v+a_w$. Thus the whole comparison has value $2d_t$, regardless of our choice of roots.

We will keep a list $u$ of $\widetilde O(\sqrt n H^2)$ variables representing signed sums of one or two inputs each. We also use variables $z_\tau$ representing the gaps $d_\tau$ that occur on kept edges. The label of an edge added at time $t$ may only use $u$ and $z_\tau$ with $\tau\le t$. Write $\Phi(u,z)$ for the $2n$ expressions just described and $u^*$ for the actual values of $u$. For every good comparison we then have
\begin{equation}\label{eq:map}
           h_t\Phi(u,z)=g_tu+\sum_{\tau\le t}c_{t\tau}z_\tau,
                     \qquad h_t\Phi(u^*,d)=2d_t .
\end{equation}
Here $g_t$ is a row vector. The first equality is a formal identity. We never evaluate these expressions on the reals. We next show how to choose the variables $u$ and the edges of the forest so that almost all comparisons are good.

\subsection{Choosing a random subset of the inputs}

Consider again the comparison $x_i+y_j>x_{i'}+y_{j'}$. If we chose both $x_i$ and $y_j$ as variables of $u$, we could add the edge representing $-x_{i'}-y_{j'}$ with label $z_t-x_i-y_j$. We say that this comparison gives rise to a \emph{request} for the edge representing $-x_{i'}-y_{j'}$, and call $(i,j)$ the indices of the request. We also make the reverse request, with indices $(i',j')$, for the edge representing $x_i+y_j$ with label $z_t+x_{i'}+y_{j'}$. Here the input elements in the labels stand for the corresponding variables of $u$. Whenever we add an edge $(v,w)$ we also add $(\bar w,\bar v)$ with the same label.

Intuitively, choosing about $\sqrt n$ positions of each list gives us about $n$ sums, comparable to the number of edges in a forest. The difficulty is that even if a vertex participates in $n$ requests, all of them may have the same first index. In this case, unless we choose this particular index, none of these requests results in an edge. We start by considering comparisons in which no such index occurs too often.

Call a pair consisting of one of $x_i,y_j$ and one of $-x_{i'},-y_{j'}$ a \emph{cross pair}. Count occurrences of each cross pair separately in each matching and for each choice of positions. Put $r_0:=\ceil{\sqrt n}$. Call a comparison \emph{light} if each of its cross pairs has occurred fewer than $r_0$ times, counting the present occurrence. We first handle the light comparisons.

We choose $\ell$ independent random subsets of the $2n$ input positions in each of $2\ceil{\log(4n)}+1$ independent rounds. In each subset choose each input position independently with probability $\pi$, a power of two in $[H^2/\sqrt n,2H^2/\sqrt n)$. Add all chosen positions to $u$. With probability $1-O(n^{-10})$ there are $O(\sqrt n H^2\log^2 n)$ of them. We scan the light comparisons in order and add the edge of a request whenever both its indices occur in the same subset. Use the same subsets for all matchings and both directions. We show that in each round, for almost every request whose endpoints are still disconnected, the component of at least one endpoint grows substantially.

\begin{claim}\label{cl:light}
With probability $1-O(n^{-9})$, all but $\widetilde O(N/H)$ light comparisons are good.
\end{claim}
\begin{proof}
For the analysis we expose the random subsets one round at a time. At the end of each round, consider the graph containing the edges of the requests whose indices occurred together in some subset exposed so far, including $(\bar w,\bar v)$ whenever we add $(v,w)$. Thus it suffices to follow one of these two edges for each request. By the component of a vertex at time $t$ we mean its component using only edges of requests of time at most $t$. Inserting these edges in chronological order and keeping only a forest preserves all these components.

Fix a matching and a direction, and condition on the subsets of all preceding rounds. For each request whose endpoints are in different components at its time, charge the request to the endpoint $v$ in the smaller component, breaking ties by vertex number. Group the requests charged to $v$ according to the integer $a$ for which this component has size in $[2^a,2^{a+1})$. Order the requests in each group by time. Thus the groups, including the first $b:=\ceil{n/H}$ requests of each group of size at least $b$, are fixed \emph{before} exposing any of the subsets of the present round.

Consider the first $b$ requests in any such group. Their indices form a bipartite graph with $b$ distinct edges, since entries in a matching are distinct. Its maximum degree is at most $2r_0$, as one index together with $v$ specifies a cross pair, with at most two choices for the position of $v$.

Expose one of the new subsets and let $Z$ count the edges with both ends chosen. Disjoint edges contribute no covariance and each edge meets at most $4r_0$ other edges. Thus, by Chebyshev's inequality,
\[
      \mathbb E Z=b\pi^2,\qquad
      \mathop{\rm Var} Z\le b\pi^2+4br_0\pi^3,\qquad
      \Pr[Z=0]\le\frac{1}{b\pi^2}+\frac{4r_0}{b\pi}=O(1/H).
\]
The probability that all $\ell$ subsets miss these $b$ requests is at most $(O(1/H))^\ell$, for every fixing of the preceding rounds. Taking a union bound over the groups, matchings, directions and rounds, we hit all such groups among their first $b$ requests with probability $1-O(n^{-9})$.

The request we hit joins two components which, using just the preceding rounds, both had size at least $2^a$ at its time. Hence, after the present round, $v$ belongs to a component of size at least $2^{a+1}$ at \emph{every later request of the group}.

For a fixed request consider the sum of the logarithms, rounded down separately, of the two component sizes at its time. This sum never decreases and is at most $2\floor{\log(4n)}$. In each round in which the request stays disconnected the sum increases by at least one, unless the request is among the first $b$ in its group. Hence every request still disconnected after all the rounds was among the first $b$ in some round. There are $O(nb\log^2 n)$ such exceptions per round, counting also the groups of size less than $b$. As a comparison is good if both requests are connected at its time, this proves the claim.
\end{proof}

\subsection{Repeated cross pairs}

If we add the sum of a repeated cross pair to $u$, we can add the edges of both pairs at every subsequent occurrence. As there may be too many repeated pairs, we use the first $r_0$ occurrences of each pair to decide whether we need a new variable for it.

Keep a second, auxiliary forest. Process the cross pairs in order of their $r_0$-th occurrences, breaking ties arbitrarily and ignoring pairs occurring fewer than $r_0$ times. For each such cross pair, consider the $r_0$ edges representing the complementary pairs in its first $r_0$ occurrences. They have maximum degree at most two, counting a loop twice. Indeed, fixing one more index fixes an entire entry in the matching.

If one of these edges has its endpoints connected in the auxiliary forest, subtract the corresponding path sum from the gap of that occurrence. This gives an expression for our cross pair. Otherwise add the sum of the cross pair to $u$ and add all $r_0$ edges to the auxiliary forest, each labeled by its own gap minus the new variable.

We add only $O(n\log n/r_0)$ variables this way. Indeed, before inserting any of the $r_0$ edges, mark for each edge the endpoint in the smaller of its two components, breaking ties arbitrarily. At least $r_0/2$ distinct vertices are marked. After the insertions the component of each marked vertex contains both old components and hence has at least doubled in size. A vertex can thus be marked for only $O(\log n)$ different cross pairs.

Let $t$ be the time of the $r_0$-th occurrence. Every edge already in the auxiliary forest was inserted by time $t$ and uses a gap of time at most $t$. Thus the expression for the cross pair uses only gaps of time at most $t$. We can use it to add the four corresponding edges to the original forest at this and every subsequent occurrence. All comparisons which are not light are therefore good. Using a separate auxiliary forest ensures that each label uses at most one auxiliary path. Thus the sum of the absolute values of the coefficients in~\eqref{eq:map} is $O(n^2)$, which we bound by $n^4$.

\paragraph{Running time.}
Sort the cross pairs by matching, positions, indices and time. The lists of $r_0$ occurrences inspected have total length at most $4M$. Build the auxiliary forest first, recording when each expression becomes available. Then scan the comparisons, testing the $O(\log^2 n)$ subsets directly and marking the good comparisons. Maintain component names by renaming the smaller component at a union. The total time is $O((M+n)\log^2 n)$.

Only $O(n)$ gap variables are needed. Indeed, each edge kept in the auxiliary forest uses one gap. Each edge kept in the original forest uses at most two more gaps and at most one path in the auxiliary forest. We represent a path sum by the difference of the two potentials at its endpoints. Computing the auxiliary potentials, then the original potentials and finally the outputs of $\Phi$ takes $O(n)$ additions and subtractions. For any one comparison we can find all its coefficients in~\eqref{eq:map} in $O(n)$ time by going backwards through these operations, passing each coefficient to both arguments with the appropriate signs.

\section{Partitioning the inequalities into smaller systems}\label{sec:fit}

We now have $q_0:=|u|=\widetilde O(\sqrt n H^2)$ variables, together with $O(n)$ additional variables representing gaps. In this section we show how to take advantage of the fact that the gaps are only used in comparisons with at least as large a gap. Recall that for each good comparison
\[
          g_tu^*+\sum_{\tau\le t}c_{t\tau}d_\tau=2d_t,\qquad
                    \sum_{\tau\le t}|c_{t\tau}|\le n^4 .
\]
Thus a relative error of $n^{-5}$ in each gap changes the left hand side by at most $d_t/n$. Also,
\begin{equation}\label{eq:small}
                         |g_tu^*|\le (2+n^4)d_t .
\end{equation}
There is no such bound on the individual variables of $u$.

\subsection{Approximating gaps of comparable sizes}

We call a group of gaps lying in an interval $[\mu,2\mu)$ a \emph{bin}. Suppose first that all gaps used by $\Phi$ lie in a single bin. Rounding them down to multiples of $\mu/n^5$ would suffice. How can we do anything of this sort if all we can do with the inputs is compare sums of a constant number of them? The following procedure plays the role of finding one digit at a time in a sufficiently large base.

\begin{claim}\label{cl:net}
Given $m$ gaps in $[\mu,2\mu)$, we can assign each gap $d_\tau$ a sum $D_\tau$ of a constant number of variables, using $O(\min\{m,H^2\})$ variables in total. For some setting of the variables, $0\le d_\tau-D_\tau\le\mu/n^5$ for every $\tau$. Finding the expressions takes $O(m\log n)$ time.
\end{claim}
\begin{proof}
Let $K$ be the smallest power of two at least $H^2$. Given numbers in an interval of length $w$, find the smallest and largest members $a',b'$. Put each member $r$ in the first part if $r+r\le a'+b'$ and in the second part otherwise. Each part has diameter at most $w/2$. Repeat for $\log K$ levels, always using the extreme \emph{members} of each part. We never need to form a midpoint.

Choose the minimum of each nonempty part as its representative and subtract it from all members of the part. All remainders now lie in the \emph{same} interval $[0,w/K]$. Thus we can put them all together and use only $K$ new representatives in the entire next round.

Start with $w=\mu$ and perform $a:=\ceil{5/(2\delta)}$ rounds. As $K\ge n^{2\delta}$, the final remainders are at most $\mu/K^a\le\mu/n^5$. Introduce a variable for each representative and let $D_\tau$ be the sum of the $a$ variables corresponding to the successive representatives of $d_\tau$. Their actual values witness the claim. There are at most $a\min\{m,K\}$ variables.

Initially each gap is a sum of two inputs minus a sum of two inputs. Subtracting a representative at most doubles the number of terms of each sign. We do this once per \emph{round}, independently of the number of levels in the round. Thus at the beginning of round $i$ each remainder has at most $2^i$ terms of each sign. Moving negative terms to the other side, even the test $r+r\le a'+b'$ against the two extreme members $a',b'$ compares sums of at most $2^{i+2}$ inputs each. At each level we scan the nonempty parts in $O(m)$ total time.

\end{proof}

In the case of a single bin, the inequalities $g_tu+\sum_{\tau\le t}c_{t\tau}D_\tau>0$ are therefore feasible and we have introduced only $O(H^2)$ variables in addition to the $q_0$ variables of $u$. By Claim~\ref{cl:sample} it suffices to satisfy almost all the inequalities of a small sample.

\subsection{A change of variables}

For arbitrary gaps we could put gaps of comparable size in one bin and apply Claim~\ref{cl:net} to each bin separately. Unfortunately, there may be $\Theta(n)$ bins.

Suppose for a moment that $g_t=0$ for all $t$. Group consecutive bins into blocks and in each inequality keep only the terms belonging to its own block. If we give up on comparisons too close to the beginning of each block, all the omitted gaps will be negligible. We can now solve each block independently. Afterwards we can multiply the values in each block by a sufficiently large power of two to make the contribution of all earlier blocks negligible again.

The difficulty is that a variable of $u$ may occur in every block. The bound~\eqref{eq:small} suggests a change of variables. Use the \emph{values of the linear forms} $g_tu$ themselves as variables. We can of course only do this for linearly independent forms.

For example, suppose the first three forms are $u_1-u_2$, $u_1+u_2$ and $2u_1$. If the first comparison has a very small gap then $u_1-u_2$ is small, even though neither $u_1$ nor $u_2$ need be small. Taking $v_1=u_1-u_2$ and $v_2=u_1+u_2$ as our variables, the third form is $v_1+v_2$. If its gap is large we can ignore $v_1$.

Scan the good comparisons in order, keeping $g_t$ if it is independent of the previously kept rows. Denote the kept indices, called \emph{pivots}, by $p_1<\cdots<p_k$. Put $v_j:=g_{p_j}u$. For each good comparison $t$, write $g_t$ as a linear combination of the pivot rows kept up to and including time $t$. Denote its coefficients by $\alpha_{tj}$, with $\alpha_{tj}=0$ for $p_j>t$. We get
\begin{equation}\label{eq:tri}
         h_t\Phi(u,z)=\sum_{p_j\le t}\alpha_{tj}v_j+\sum_{\tau\le t}c_{t\tau}z_\tau .
\end{equation}
Now \emph{every} variable on the right has a time, and only variables of time at most $t$ occur. By~\eqref{eq:small}, the original value of any variable of time $s$ is at most $n^5 d_s$ in absolute value. The difficulty is that the new coefficients $\alpha_{tj}$ may be large.

\paragraph{Finding a basis.}
Recall that computing even a single row $g_t$ using the forest takes $O(n)$ time. We can avoid computing the rows which are linear combinations of previous rows as follows. We work modulo a prime $p$ and choose a uniformly random vector $w$ orthogonal to all the rows kept so far. Evaluating $\Phi(w,0)$ once in $O(n)$ time lets us evaluate $g_tw=h_t\Phi(w,0)$ in \emph{constant} time for every subsequent comparison. Clearly, $g_tw=0$ whenever $g_t$ is in the span of the rows kept so far. The first row outside the span defines a nonzero linear functional on the orthogonal complement. Thus, its product with $w$ vanishes with probability exactly $1/p$. Use $20$ independent vectors. At the first nonzero product, obtain the row in $O(n)$ time, keep it and choose fresh vectors. Maintaining echelon form and choosing free coordinates uniformly takes $O(q_0^2)$ field operations per pivot. Conditioning at each stage on having found all previous pivots correctly, the probability of missing the next one is at most $p^{-20}$. There are at most $q_0+1$ stages.

We choose $p$ uniformly among the primes in $[n,n^{3/2}]$. We list them once by sieving in $\widetilde O(n^{3/2})$ time. There are $\Omega(n^{3/2}/\log n)$ of them.\footnote{For $r=\floor{n^{3/2}/2}$, $\binom{2r}{r}\ge 2^{2r}/(2r+1)$. The exponent of a prime $p$ in this binomial coefficient is $\sum_{a\ge1}(\floor{2r/p^a}-2\floor{r/p^a})\le\log_p(2r)$, so each prime contributes a factor of at most $2r$. Discarding primes below $n$ does not affect the bound.}
Fix a nonzero $k$ by $k$ minor of the correct basis over the rationals. It has $O(k\log n)$ bits. Unless $p$ divides it, every prefix of the rows has the same rank modulo $p$ as over the rationals. Indeed, the basis rows remain independent and the rank of any prefix cannot increase. A trial thus returns the correct list except with probability $\widetilde O((q_0+1)/n^{3/2})$. Use $40$ independent trials and take a list occurring in a strict majority, reporting failure if there is none. The probability of failure or error is $O(n^{-10})$. The total time is $O(M)+\widetilde O(n^{3/2}+nq_0+q_0^3)$.

Choose $k$ columns giving a nonsingular $k$ by $k$ matrix $P$ of the pivot rows, using the echelon form of any trial giving the majority list. A minor which is nonzero modulo a prime is also nonzero over the rationals. Restricting to these columns preserves every linear dependence, and the pivot rows remain independent. Thus $\alpha_t=g_tP^{-1}$, where on the right we restrict $g_t$ to the chosen columns. In particular, \emph{any} assignment $v$ to the pivots can be realized by setting the chosen coordinates of $u$ to $P^{-1}v$ and the remaining coordinates to zero. The original value $v_j^*$ of a pivot is still $g_{p_j}u^*$ before restriction.

\subsection{Bounding the coefficients after the change of variables}

To be able to ignore an earlier variable $v_j$ in a much later comparison $t$, we need an upper bound on $|\alpha_{tj}|$. A bound depending on the total number of pivots would be too large. Instead, we give each pivot a weight and bound $|\alpha_{tj}|$ in terms of the total weight of the pivots between $p_j$ and $t$.

Let $\rho_j$ be the distance of row $j$ of $P$ from the span of the preceding rows. Let $U=n^5$ and $w_j:=\ceil{\log(4U/\rho_j)}$. Each row has length at most $U$. By Gram--Schmidt, $\prod_j\rho_j=|\det P|\ge1$. Thus
\[
                          \sum_jw_j\le k\log(8U).
\]
In particular, although an individual weight may be large, the average weight is only $O(\log n)$.

\begin{claim}\label{cl:coeff}
Let $r$ be the number of pivots of time at most $t$. For $j\le r$ we have $|\alpha_{tj}|\le 2^{w_j+\cdots+w_r}$.
\end{claim}
\begin{proof}
Subtract the terms in the expansion of $g_t$ in reverse order, starting with a vector of length at most $U$. Just before subtracting the $i$-th term, the projection perpendicular to the preceding rows has length $|\alpha_{ti}|\rho_i$. Thus subtracting this term increases the length by a factor of at most $1+U/\rho_i$. Hence
\[
                   |\alpha_{tj}|\le (U/\rho_j)\prod_{i=j+1}^r(1+U/\rho_i)\le 2^{w_j+\cdots+w_r}.
                   \qedhere
\]
\end{proof}

\paragraph{Computing the weights.}
Put $G:=PP^T$. If $\Delta_j$ is its leading principal minor of order $j$, then $\rho_j^2=\Delta_j/\Delta_{j-1}$, with $\Delta_0=1$. We obtain $w_j$ by comparing shifted integers. Compute also
\[
              T:=P^T\operatorname{adj}(G),\qquad P^{-1}=T/\Delta_k.
\]
If $k=0$ we take $\Delta_0=1$ and skip the computation. Otherwise, the minors and the entries of $T$ have fewer than $s:=100(k+1)\ell$ bits by Hadamard's bound. Compute them modulo $p^s$ for a fresh prime $p$ chosen as above and take the representatives closest to zero. We need all leading minors to be invertible modulo $p^s$. The product of the $\Delta_j$'s has $O(k^2\log n)$ bits, so a prime divides one of them with probability $\widetilde O(k^2/n^{3/2})$. We detect this during the computation and try up to $40$ independent primes, failing with probability $O(n^{-10})$.

For completeness, split $G$ into blocks $E,F,F^T,J$ with $E$ of about half the size. Recursively invert $E$ and then $J-F^TE^{-1}F$. Block elimination gives the inverse of $G$ with a constant number of matrix multiplications. Each leading minor extending $E$ is $\det E$ times the corresponding leading minor of the second matrix. Hence we obtain all $\Delta_j$'s, and $\operatorname{adj}(G)=\Delta_kG^{-1}$. Reject a prime if a scalar pivot is divisible by it. Otherwise lift the inverse of a pivot $a$ modulo $p$ to one modulo $p^s$ by $x\gets x(2-ax)$, doubling the precision each time. Multiplication of two $k$ by $k$ matrices of $\widetilde O(k)$-bit integers takes $\widetilde O(k^{3.4})$ time by fast matrix and integer multiplication~\cite{CW90,SS71}. Summing over the recursion gives the same time bound.

\subsection{Cutting the sequence into blocks}

We may assume that there is at least one good comparison, as otherwise we can use two lists of zeros and break ties as below. List in increasing order the distinct times of the variables on the right of~\eqref{eq:tri}, including the pivots. There are $O(n)$ such times. Starting with the first listed gap $\mu_1$, put all listed gaps in $[\mu_1,2\mu_1)$ in the first bin. Start the next bin at the first listed gap not included so far, and so on. Denote the first gap in bin $i$ by $\mu_i$. Apply Claim~\ref{cl:net} separately to the listed gaps in each bin, using disjoint sets of variables in different bins.

The gap of a comparison need not itself be listed. Assign comparison $t$ to the bin $i(t)$ of the last listed time at most $t$. Such a time exists for a good comparison by~\eqref{eq:tri}, since $2d_t>0$. In particular, all variables used by this comparison are in bin $i(t)$ or earlier bins. We have
\[
       \mu_{i(t)}\le d_t,\qquad
       d_t<2\mu_{i(t)}\text{ if $t$ is listed},\qquad \mu_{i+1}\ge2\mu_i.
\]
Grouping the gaps into bins and applying Claim~\ref{cl:net} are the only steps in which we compare sums of more than four input elements each. They require $O(n\log n)$ comparisons. In fact, we have so far spent $O((M+n)\log^2 n)+\widetilde O(n^{1.9})$ time. From now on we use only the auxiliary integers until the final searches and the sorting within buckets.

We would like to group every $H$ consecutive bins into one block and solve the inequalities of each block separately. Going back one bin decreases $\mu_i$ by a factor of at least two, while going back across pivot $j$ may increase its coefficient by a factor of $2^{w_j}$. Thus, we want to avoid separating two bins if the total weight of the pivots between them is large compared to their distance. Denote by $W_i$ the sum of the weights of the pivots in bin $i$, and let $W[a,b]:=\sum_{i=a}^bW_i$. We allow a cut after bin $c$ only if
\begin{equation}\label{eq:cut}
             4W[a,b]\le b-a+1\qquad\text{whenever }a\le c<b .
\end{equation}
Here is a simple way to ensure this. Scan from left to right with a counter initially zero. At bin $i$ add $4W_i$, subtract one if positive and forbid a cut just after $i$ if the counter is still positive. Do the same from right to left, forbidding cuts just before bins. At most $8\sum_i W_i=O(k\log n)$ cuts are forbidden, as each accounts for a subtraction. For an allowed cut there must be at least $4W[a,c]$ subtractions in $[a,c]$ in the forward scan and $4W[c+1,b]$ in $[c+1,b]$ in the reverse scan. This proves~\eqref{eq:cut}.

Choose a residue modulo $H$. Make every allowed cut after a bin whose index has this residue. The resulting groups of consecutive bins are called \emph{blocks}. Discard the comparisons assigned to the first $J:=100\ell$ bins after each cut. Each comparison can be discarded for at most $J$ choices of the residue. Thus some choice loses at most $MJ/H$ comparisons. For sufficiently large $n$ we have $J<H$, so the discarded intervals for a fixed choice are disjoint. Using prefix sums of the numbers of comparisons in the bins, we count the losses for all choices in a single scan and choose the best residue.

\begin{claim}\label{cl:local}
In each remaining good comparison replace $z_\tau$ by $D_\tau$ and delete all terms from earlier blocks. The resulting system of strict inequalities is feasible in each block separately.
\end{claim}
\begin{proof}
Use the original pivot values $v_j^*$ and the representatives witnessing Claim~\ref{cl:net}. The error from approximating the gaps of the current block is at most $d_t/n$. Consider a term we omitted from bin $a$ and put $b=i(t)$. There is a cut between the bins and $b-a\ge J$. Its variable had absolute value at most $2n^5\mu_a$ and its coefficient is at most $n^4 2^{W[a,b]}$ in absolute value by Claim~\ref{cl:coeff}. Since $\mu_a\le 2^{-(b-a)}\mu_b$ and $4W[a,b]\le b-a+1$ by~\eqref{eq:cut}, the contribution of this term is at most
\[
          2n^9\,2^{(b-a+1)/4-(b-a)}\mu_b\le n^{-50}d_t.
\]
Originally the sum was $2d_t$. Omitting even $O(n)$ such terms leaves it positive.
\end{proof}

\subsection{Satisfying most of the inequalities in each block}

Consider a block with $q$ variables. These are the pivots in the block and the variables introduced in its bins by Claim~\ref{cl:net}. If there are no remaining inequalities, set all these variables to zero. Otherwise, sample $m:=qH\ell^2$ of the remaining inequalities independently and uniformly with repetitions. Write the sampled system as $Fz>0$, using $z$ here for the vector of variables of the block. By Claim~\ref{cl:local} and scaling, the system
\[
                                      Fz\ge\mathbf 1
\]
is feasible. Why do we ask for a margin of one? When we put back the terms from earlier blocks we will make their total contribution smaller than the margin. Applying Claim~\ref{cl:sample} to the inequalities with right hand side \emph{one}, it suffices to find an integer vector satisfying all but $m/(2H)$ of the sampled inequalities. With probability $1-O(n^{-8})$ over all the blocks, at most a $1/H$ fraction of the remaining inequalities in each block will then fail to have margin one.

We will multiply the solution of each block by a power of two large enough for it to dominate the solutions of all previous blocks. We thus need to bound the \emph{sum} of the bit lengths of the solutions. Even if a block contains only one pivot, an entry of $F$ may have $O(k\log n)$ bits. Paying this much for each such block would be too expensive.

For a matrix $F$, let $D(F)$ be the ratio of the largest to the smallest absolute value of a nonzero square minor, including the empty minor of value one. Put
\[
                         b(F):=\ell+\ceil{\log D(F)} .
\]
There exists a solution $z^*$ of $Fz\ge\mathbf 1$ with $\|z^*\|_\infty\le qD(F)$. Indeed, restrict to independent columns spanning the column space of $F$ and start with any feasible solution. As long as the tight rows do not span the space of the remaining coordinates, move in a nonzero direction orthogonal to them. Some row has a nonzero product with this direction, so by choosing its sign we can move until another independent row becomes tight. Solve a full set of independent tight equations by Cramer's rule. Expanding the numerator along the column of ones gives a sum of at most $q$ signed minors, proving the bound.

It is tempting to simply minimize $\|Fz-\mathbf 1\|^2$. The difficulty is that the entries of $Fz^*$ may be of very different orders of magnitude. We multiply the rows of $F$ by positive weights and try to make the weighted values close to one. As long as too many are small, the geometric mean of the weights increases by a fixed factor in each iteration. On the other hand, we can bound their arithmetic mean by a linear function of the number of iterations. We prove the following lemma in Appendix~\ref{sec:least}.

\begin{lemma}\label{lem:least}
Let $F$ be a rational $m$ by $q$ matrix, with $1\le q\le m\le n$, given using $s(F)$ bits, where $s(F)$ is polynomial in $n$. If $Fz\ge\mathbf 1$ is feasible, we can find an integer vector with $O(b(F))$ bits per coordinate satisfying all but at most $m/(2H)$ of the inequalities in time $\widetilde O(Hm^{2.9}b(F)+s(F))$. We need not know $b(F)$ in advance.
\end{lemma}

For a matrix of word-sized integers, Hadamard's bound gives $b(F)=O(q\log n)$. This explains the bound $\widetilde O(Hm^{3.9})$ used in Section~\ref{sec:forest}. Our matrices are rational and some of their entries may be much larger. All the large coefficients, however, arise from multiplying by the \emph{same} matrix $P^{-1}$. The following claim allows us to pay for this multiplication only once in bounding the bit lengths.

\begin{claim}\label{cl:budget}
Write $F_i$ for the sampled matrix of block $i$ and $q_i$ for its number of variables. For a block with no inequalities let $F_i$ have no rows, so $b(F_i)=\ell$. For any nonempty set $\mathcal I$ of blocks,
\[
                \sum_{i\in\mathcal I} b(F_i)
                         =O\left(\left(k+\sum_{i\in\mathcal I}q_i\right)\log n\right).
\]
If none contains a pivot the $k$ term can be omitted.
\end{claim}
\begin{proof}
Choose a square submatrix $B_i$ of nonzero determinant from each $F_i$, for $i\in\mathcal I$, allowing also the empty submatrix. We claim that the \emph{product} of their determinants is, up to sign, a single integer determinant divided by $\det P$.

Start with the block diagonal matrix with blocks $B_i$ in their original order. Put back all $k$ pivot columns, keeping the selected ones in place and inserting the missing ones. On these columns restore the full row $\alpha_t$ of every selected comparison $t$, including the coefficients of pivots in earlier blocks. Leave the selected columns of representatives unchanged. For each inserted column add a row with a single one in that column. We again have a square matrix. Expanding along the added rows deletes exactly the inserted columns. What remains is block lower triangular with diagonal blocks $B_i$, since a row never uses a later pivot.

Now multiply the $k$ pivot columns, taken in pivot order, on the right by $P$. This multiplies the determinant by $\det P$. On these columns each restored row becomes $\alpha_tP=g_t$ and each added row becomes a row of $P$. All entries, including those in the columns of representatives, are now polynomially bounded integers. We have thus constructed an integer matrix $C$ of order at most $k+\sum_{i\in\mathcal I}q_i$ satisfying
\[
                        |\det C|=|\det P|\prod_{i\in\mathcal I}|\det B_i|.
\]

Apply this construction first with a largest and then with a smallest nonzero minor of each matrix, in absolute value. The factor $|\det P|$ cancels. Hence $\prod_{i\in\mathcal I}D(F_i)$ is the ratio of two positive integers, each at most $n^{O(k+\sum_{i\in\mathcal I}q_i)}$ by Hadamard's bound. Taking logarithms proves the claim, as $q_i\ge1$ for every block. For blocks without pivots the entries are already small integers and we can omit the pivot columns altogether.
\end{proof}

\paragraph{Running time.}
There are $O(n)$ variables in total by Claim~\ref{cl:net}. Thus $\sum_i b(F_i)=O(n\log n)$. We need a better bound for the blocks containing pivots, as these may be much larger than the other blocks.

A block without pivots has at most $H$ bins. Indeed, the forward counter is zero at its left boundary and the backward counter is zero at its right boundary. Both stay zero throughout the block, so no internal cut is forbidden. Such a block has $O(H^3)$ variables and $\widetilde O(H^4)$ sampled inequalities.

A block containing $f$ forbidden cuts has at most $(f+1)H$ bins, as every internal cut of the chosen residue was forbidden. There are at most $k$ blocks containing pivots and $O(k\log n)$ forbidden cuts in all. Thus the blocks containing pivots have a total of $O(Hk\log n)$ bins. As $k\le q_0=\widetilde O(\sqrt n H^2)$, they have a total of $\widetilde O(\sqrt n H^5)$ variables and $\widetilde O(\sqrt n H^6)$ sampled rows. By Claim~\ref{cl:budget}, the sum of the $b(F_i)$'s over just these blocks is $\widetilde O(\sqrt n H^5)$.

In particular each system has fewer than $n$ rows for sufficiently large $n$. Bounding $m^{2.9}$ in Lemma~\ref{lem:least} separately for the two types of blocks and summing the bit bounds, the time for solving the systems, apart from reading them, is at most
\[
  \widetilde O\left(Hn(H^4)^{2.9}+H(\sqrt n H^6)^{3.9}\right)
      =O(n^{1.99}),
\]
as the exponent of $n$ in the second term is $1.95+24.4\delta\le 1.9744$.

It remains to form the systems. Compute the matrix of $\Phi$ in $O(n^2)$ time by evaluating it on the $O(n)$ unit vectors. Each coefficient of $h_t\Phi$ is now available in constant time. For blocks without pivots we need only their own gap columns. There are $O(n)$ such columns in total, each read at most $\widetilde O(H^4)$ times. For each gap we add its coefficient to the coefficient of each of its $O(1)$ representatives.

For blocks containing pivots we can read all $O(n)$ coefficients per sampled row. Multiply all their restricted rows $g_t$ by $T$ at once to obtain $\Delta_k\alpha_t$. This takes $\widetilde O((\sqrt n H^6)^{2.4}(k+1))$ time. The coefficients have common denominator $\Delta_k$ and $\widetilde O(k+1)$ bits each. Thus $\sum_i s(F_i)$ is at most $\widetilde O(nH^4+(\sqrt n H^6)^2(k+1))$. Including the time for reading all systems, the total running time is $O(n^2)$.

\subsection{Combining the solutions}

It remains to combine the solutions of the different blocks into one solution. To this end, we multiply the solution of each block by a sufficiently large power of two so that the terms omitted from its inequalities cannot affect their signs.

Let $r_i$ bits suffice for the absolute values of all pivot values $v_j$ and gap values $D_\tau$ of block $i$. Let $V_i$ be the sum of the bin weights in this block. Starting with $f_1=0$, shift the values of block $i$ by $f_i$ bits, where
\[
                       f_{i+1}=f_i+r_i+V_i+V_{i+1}+100\ell .
\]
We have $\sum r_i=O(n\log n)$ by Claim~\ref{cl:budget}, as each $D_\tau$ sums a constant number of variables. Also $\sum V_i=O(k\log n)$. Thus all the shifts are $O(n\log n)$.

Consider a comparison in block $j$ satisfying its local inequality with margin one. Its own block now contributes at least $2^{f_j}$. A term from block $i<j$ contributes in absolute value at most
\[
              n^4\, 2^{V_i+\cdots+V_j} 2^{f_i+r_i}
                         \le n^4\,2^{f_j-100\ell}
\]
by Claim~\ref{cl:coeff}. Even $O(n)$ such terms cannot reverse the comparison.

Denote the shifted vectors of pivot and gap values by $v'$ and $d'$. Use the two lists
\[
                              \Phi(Tv',\Delta_k d'),
\]
padding $Tv'$ with zeros in the unused positions. Since $PT=\Delta_k I$, the pivot values are now $\Delta_k v'$ and the gap values are $\Delta_k d'$. Thus we have multiplied each left hand side in~\eqref{eq:tri} by the same positive integer $\Delta_k$. For $k=0$ use $u=0$ and $\Delta_0=1$.

All numbers have $O(n\log n)$ bits. To form $Tv'$ multiply only the unshifted values and keep the shifts separately. Each product has $\widetilde O(\sqrt n H^5)$ bits by Claim~\ref{cl:budget} for a single block. Put the bits of the products in counters at the appropriate positions and propagate carries once per sum, treating the two signs separately. The counters fit in words. Similarly multiply each unshifted $D_\tau$ by $\Delta_k$ before shifting. Computing and scanning all the unshifted products takes $\widetilde O((k^2+n)\sqrt n H^5)$ time, and propagating the carries in $Tv'$ takes $\widetilde O(nk)$ time. Both are $o(n^2)$. Writing all shifted values in full and performing the $O(n)$ additions and subtractions of $\Phi$ takes $O(n^2)$ word operations, as each number occupies $O(n)$ words.

We lost $\widetilde O(N/H)$ comparisons in the forests, at most $MJ/H$ at the cuts and at most $M/H$ in solving the systems. This is less than $N/\sqrt H$ in total. Translate each list to be nonnegative, multiply by $N+1$, and add $(i-1)n$ and $j$ to positions $i$ and $j$ of the two lists, respectively. This breaks ties lexicographically while preserving strict comparisons. Denote the resulting lists by $A,B$. By Claim~\ref{cl:enforce}, with probability $1-O(n^{-8})$ the order of $A+B$ agrees with the true order after deleting at most $N/L^{10}$ entries.

\section{Approximate partitioning using the integer sums}\label{sec:search}

We are now ready to partition the elements of $X+Y$ into buckets as described in Section~\ref{sec:soft}. For an entry $e=(i,j)$ let $a_e:=A_i+B_j$. Recall that the order of the $a_e$'s agrees with the order of the $s_e$'s after deleting at most $N/L^{10}$ entries.

For all but $O(N/L^4)$ entries $e$, the $L^6$ entries immediately preceding $e$ and the $L^6$ entries immediately following $e$ are the same, and appear in the same order, in both lists. Here and below, if there are fewer than $L^6$ entries on either side we take all of them. Indeed, we can transform one list into the other by at most $N/L^{10}$ deletions followed by as many insertions. Each deletion or insertion affects only the deleted or inserted entry and the $L^6$ entries on either side of it.

Fix such an $e\notin S$. Consider any entry $f$ whose rank differs from that of $e$ by at least $L^5$ and at most $L^6$. By the choice of the sample in Section~\ref{sec:sample}, there is at least one sampled entry strictly between $e$ and $f$ and there are at most $3L^2$ such entries. Thus, finding \emph{any one} of them gives us the rank of $s_e$ in the sorted sample up to an additive error of $3L^2$. We show that for this purpose it suffices to know one bit position, namely the first bit in which $a_e$ and $a_f$ differ.

\subsection{Finding a sampled sum given a prefix length}

Suppose that $a_e<a_f$ and that the longest common prefix of $a_e$ and $a_f$ has length $t$. Consider the sampled sums having the same first $t+1$ bits as $a_e$. They form a consecutive range in the sample sorted according to $A+B$, and are all smaller than $a_f$. If the last sum in this range is larger than $a_e$, it is between $a_e$ and $a_f$. Otherwise the first sampled sum following the range must be between them. The latter holds also if the range is empty, in which case we use its insertion position.

As we do not know which of $a_e$ and $a_f$ is larger, we take the first and last elements of the range and the elements immediately preceding and following it, whenever they exist. Note that the same argument works with \emph{any} prefix of $a_e$ of length larger than $t$. Note also that the prefix of length $t$ occurs in the sample, as it is common to all the sums between $a_e$ and $a_f$.

We would like to find a short list of possible values of $t$. Even two consecutive integers, say $011\ldots1$ and $100\ldots0$, may have no common prefix. It will be more convenient to first estimate the order of magnitude of the difference between the integers. We define the \emph{scale} of a pair of entries to be
\[
                             \sigma(e,f):=\floor{\log|a_e-a_f|}.
\]
In particular, the scale of a pair is unchanged if we add the same integer to both sums.

Let $d$ be the number of bits of the largest sum, so $d=O(n\log n)$. We use two representations of length $D:=d+3$. In the first we write the sum itself, padding it with leading zeros. In the second we add the integer $\floor{2^D/3}$ to the sum before writing it. Both fit in $D$ bits. Suppose $\sigma(e,f)=h$. In at least one representation the two integers lie in the same dyadic interval of length $w=2^{h+3}$. Indeed, the shift modulo $w$ is $\floor{w/3}$ or $\floor{2w/3}$, so the two sets of interval boundaries are at distance at least $w/4$, larger than the difference of the sums. A common prefix of length $t$ corresponds to a dyadic interval of length $2^{D-t}$. Thus for the larger $t$ of the two common prefix lengths,
\begin{equation}\label{eq:three}
                             D-t\in\{h+1,h+2,h+3\}.
\end{equation}

\subsection{Reading bits and comparing prefixes}

After $O(N)$ preprocessing we can read any bit of a sum and test equality of any two prefixes of the same length in constant time. Here is how. Use blocks of $\ell$ bits starting at the low end, allowing a shorter top block. In the second representation add the shift to each $A_i$ in advance. This costs $O(n\ceil{D/\ell})=O(N)$ time. Treat both representations identically.

Write $a\bmod 2^s$ for the last $s$ bits of $a$. The carry out of the last $s$ bits of $A_i+B_j$ is one if and only if
\[
                A_i\bmod 2^s > (2^s-1)-(B_j\bmod 2^s).
\]
The right hand side is just the last $s$ bits of the bitwise complement of $B_j$. Thus, all we need are the ranks of the length-$s$ suffixes of the $2n$ strings $A_i,\overline{B_j}$ among themselves, assigning equal ranks to identical suffixes. We store ranks only for $s$ a multiple of $\ell$. Start with the empty suffix and at each step sort the pairs consisting of the new block and the previous rank, in linear time by counting sort. This takes $O(n\ceil{D/\ell})=O(N)$ time. For any other $s$ first compare the partial blocks of fewer than $\ell$ bits and use the ranks of the remaining suffixes to break ties. We can now find any bit of a sum in constant time.

For a number $a$ written using $D$ bits denote its prefix of length $t$ by $\pref_t(a)$. For a prime $q$ fitting in a word, compute and store $\pref_t(a)\bmod q$ for each summand $a$ at each block boundary, in $O(N)$ time by appending one block at a time. For any other $t$ append the partial block in $O(1)$ word operations. As
\[
            \pref_t(A_i+B_j)=\pref_t(A_i)+\pref_t(B_j)+c,
\]
where $c$ is the carry out of the last $D-t$ bits, we can obtain the residue of a prefix of a sum in constant time as well.

Use as a key the residues modulo $40$ fresh independent uniform primes in $[n,n^{3/2}]$, chosen from the list constructed in Section~\ref{sec:fit}. Two different prefixes of the same length have a nonzero difference with at most $D=O(n\log n)$ distinct prime factors. A union bound over all $O(ND)$ prefixes, in both representations, bounds the probability of any collision between different prefixes of equal length by
\[
               O\left((ND)^2\left(\frac{O(\log^2 n)}{\sqrt n}\right)^{40}\right)
                         =O(n^{-8}).
\]
We choose the primes after fixing the summands. This estimate covers even adaptive queries. In what follows we assume there are no such collisions.

We can now compute a longest common prefix in $O(\log D)=O(\log n)$ time by binary search, and compare two integer sums by inspecting the next bit. Sort a second copy of $S$ by the integers in $O(|S|\log^2 n)=O(N)$ time, keeping the position of each sampled entry in both orders.

\subsection{Choosing a short list for each row and each column}\label{sec:frequent}

For each sampled entry we consider the $3L^2$ entries immediately preceding it and the $3L^2$ immediately following it in the sample sorted according to $X+Y$. In particular, every two sampled entries differing in rank by at most $L^6$ in $X+Y$ are considered, as there are at most $3L^2$ sampled entries among any $L^6$ consecutive entries.

For each such pair compute the two longest common prefixes and use~\eqref{eq:three} to obtain at most three possible scales. Record each possibility in $[0,d-1]$ in the row and column of each endpoint. Put $r:=L^{10}$. In each row and each column keep one copy of each scale recorded at least $n/(4r^2)$ times. Each list has length $O(L^2 r^2)$, since each of the $n$ entries in a row or a column contributes $O(L^2)$ records. Sorting the records and constructing the lists takes $O(n+|S|L^2\log n)=O(N)$ time.

To analyze this choice of lists it will be useful to first consider the following simpler question. Given $M$ integers, how many pairs of them can we choose if, for each integer, all chosen pairs containing it have different scales?

\begin{claim}\label{cl:graph}
Let $G$ be a graph on $M$ vertices, each assigned an integer. Assume that adjacent vertices are assigned different integers and that the edges incident to any vertex have distinct scales. Then $G$ has $O(M\log(2M))$ edges.
\end{claim}
\begin{proof}
Split the vertices at the median of their integers, breaking ties arbitrarily. Charge each edge crossing the split to the endpoint farther from the median, breaking ties arbitrarily. If this distance is $u$, the edge has length in $[u,2u]$. Thus at most two scales, and hence at most two edges, can be charged to any vertex. Recurse on the two halves.
\end{proof}

What does this have to do with a matching on the entries of $A+B$? Applying Claim~\ref{cl:graph} to the matching itself gives us nothing. We would like many edges of the matching to become incident to the same vertex, without changing their scales. For this we use the fact that the entries are sums. The graph in the following proof is only used in the analysis.

\begin{lemma}\label{lem:matching}
Let $r$ be a positive integer and $\mathcal M$ a matching on the entries of $A+B$. Color both endpoints of each edge by its scale. If each color appears at most $n/(4r^2)$ times in each row and in each column, then $|\mathcal M|=O(N\log n/r)$.
\end{lemma}
\begin{proof}
Consider all tuples $(i_1,\ldots,i_r,j_1,\ldots,j_r)\in[n]^{2r}$, allowing repetitions. Assign to each such tuple the integer
\[
                             \sum_{a=1}^r A_{i_a}+\sum_{b=1}^r B_{j_b}.
\]
For each $a,b\in[r]$, if $(i_a,j_b)$ is matched to $(i',j')$, connect the tuple to the tuple obtained by replacing $i_a$ by $i'$ and $j_b$ by $j'$. The difference between the integers assigned to the two tuples is precisely $a_{(i_a,j_b)}-a_{(i',j')}$. Each such operation is reversible. Counting multiplicities, the average degree of this graph is $2r^2|\mathcal M|/N$.

Delete an edge if at either endpoint some other pair of positions gives rise to an edge of the same scale. Consider a uniform random tuple and fix $a,b$ and the values of $i_a,j_b$ giving rise to an edge. For any other pair of positions the corresponding entry is uniform either in a row, in a column, or in the whole matrix. This holds also at the other endpoint of the edge, as we only changed the two fixed coordinates. Thus, by our assumption, the probability that the edge is deleted is at most
\[
                           2(r^2-1)\cdot\frac{1}{4r^2}<\frac12.
\]
Thus at least half the edges remain, as a uniform tuple and a uniform pair of positions, conditioned on giving an edge, give a uniform directed edge with multiplicities. All parallel edges were deleted. By Claim~\ref{cl:graph} the remaining average degree is $O(\log(n^{2r}))=O(r\log n)$. Hence $r^2|\mathcal M|/N=O(r\log n)$, as desired.
\end{proof}

\begin{claim}\label{cl:frequent}
With probability $1-O(n^{-8})$, for all but $O(N/L)$ entries $e$, there exists an entry $f$ whose rank in $X+Y$ differs from that of $e$ by at least $L^5$ and at most $L^6$, such that $\sigma(e,f)$ appears in the list of either the row or the column of $e$.
\end{claim}
\begin{proof}
Consider the graph on the $N$ entries in which we connect $e$ and $f$ if their ranks in $X+Y$ differ by at least $L^5$ and at most $L^6$ and $\sigma(e,f)$ is missing from the lists of the rows and columns of \emph{both} entries. Suppose that more than $4N/L$ entries violate the claim. Partition the sorted order of $X+Y$ into intervals of $L^6$ consecutive entries, the last interval possibly shorter. In each interval repeatedly match the first and last violating entries as long as more than $L^5$ remain. All pairs we match are edges of the graph. As at most $\ceil{N/L^6}L^5$ violating entries remain unmatched, we get a matching of size at least $N/L$.

As both the integers and the lists were chosen using $S$, to apply Lemma~\ref{lem:sample} we first bound the number of graphs we could have obtained. There are at most $2^{\widetilde O(n)}$ choices for the $2n$ lists of $\polylog n$ scales each. Although the integers themselves can be quite long, their entire table of scales is determined by the signs of
\[
                       \pm(a_e-a_f)-2^j,\qquad e,f\in[n]^2,\quad 0\le j\le d .
\]
We can include all $j$ up to $n^2$, as $d\le n^2$ for sufficiently large $n$. These are only polynomially many affine functions of $2n$ variables. Thus there are only $n^{O(n)}$ such tables. The ranks in $X+Y$ are fixed by the input. Lemma~\ref{lem:sample} therefore applies simultaneously to all these graphs. With high probability we get a matching on $S$ of size at least
\[
                            \frac{N}{2L^9}.
\]

But every edge of this matching was considered when constructing the lists. Its actual scale was recorded at both endpoints. Since it was missing from all four lists, each scale occurs fewer than $n/(4r^2)$ times in each row and column of the matching. By Lemma~\ref{lem:matching} the matching has size
\[
                         O(N\log n/r)=o(N/L^9),
\]
a contradiction. This explains our choice of $r$.
\end{proof}

\subsection{Searching a list}

Replace each scale by the three possible prefix lengths given by~\eqref{eq:three}, removing repetitions. For each $e\notin S$ we search the list of its row and the list of its column, each in both representations. Consider an entry $e$ for which the $L^6$ preceding and following entries agree in both orders and for which there exists an $f$ as in Claim~\ref{cl:frequent}. This excludes only $O(N/L)$ entries. In at least one of the four searches the list contains the length $t$ of the longest common prefix of $a_e$ and $a_f$, and this prefix occurs in the sample. Denote by $x$ the representation of $a_e$ used in the current search.

Suppose we had a dictionary of \emph{all} prefixes of sampled integers, with the range of sample positions for each prefix. We could binary search the list for the largest length for which the prefix of $x$ occurs in the dictionary, and take the range given by one additional bit. The problem is that even one sampled integer can have $\Theta(n\log n)$ prefixes.

Build the compressed binary trie of the sampled integers, keeping the root, branching nodes and leaves. A node of depth $a$ stores the range of sampled integers sharing its first $a$ bits. To construct the trie on a sorted range, find the longest common prefix of the two extremes and binary search for the first integer whose next bit is one. Recurse on the two ranges, stopping at singletons. This takes $O(|S|\log n)$ time.

\paragraph{Storing a subset of the prefixes.}
All prefixes on an edge from depth $a$ to depth $b$, of lengths $a+1,\ldots,b$, give the same range. Partition $[a+1,b]$ into maximal dyadic intervals, using the complete binary tree on the depths $0,\ldots,D$, padded to a power of two. There are $O(\log n)$ pieces per edge, as at most two pieces of any size are maximal. For example, an edge from depth $4$ to depth $13$ gives the pieces $[5,5],[6,7],[8,11],[12,13]$. For each piece store just the prefix at its \emph{first} depth in a dictionary, together with a pointer to the lower endpoint of the edge. Treat the root as a separate piece $[0,0]$.

A successful lookup gives us a range. Check the full prefix of the node pointed to. If $x$ does not match it, then $x$ must be inserted immediately before or after this range, since all sampled integers in the range agree to the end of the edge. Return the neighbors of both positions and stop. Otherwise remember the deepest matched node found so far. It cannot be a leaf since $x$ is outside the sample.

It suffices to find a matched node of depth at least $t$. We can then take the range given by the next bit of $x$, using the corresponding child, and return the four guesses described at the beginning of this section. A missing child gives an empty range at the corresponding end.

For each listed length include in $Q$ the left endpoints of all dyadic intervals containing it. We keep one copy of each candidate, so $|Q|=\polylog n$. If the list is empty we skip the search. In particular $Q$ contains the start of the piece containing $t$ on the path of the common prefix. Looking up this start would give us the desired node or the two insertion positions.

\paragraph{Searching with missing prefixes.}
We cannot simply binary search $Q$. The dictionary need not contain all the shorter prefixes of a stored prefix. The following fact substitutes for monotonicity. On a root to leaf path the pieces partition the depths into dyadic intervals. If a dyadic interval $I=[a,b]$ contains the start of any piece, then $a$ itself starts a piece. Indeed, a piece starting before $a$ and containing $a$ would contain all of $I$.

Suppose $m>1$ candidates remain in $Q$. Choose a dyadic interval $I=[a,b]$ containing between $m/3$ and $2m/3$ of them. Descend from the root while a child has more than $2m/3$ candidates and then take the child containing more candidates.
\begin{enumerate}
\item Look up the prefix of $x$ of length $a$. If it is missing, discard the candidates in $I$ by the preceding fact.
\item If we matched a node deeper than $b$, discard all candidates at most $b$. Otherwise we matched a node of depth in $I$. Look up the prefix of length $b+1$, treating the lookup as unsuccessful if $b\ge D$.
\item On success discard all candidates at most $b$. On failure keep only the candidates in $I$. Indeed, a path continuing beyond $b$ from a node in $I$ must start a piece at $b+1$. A piece crossing this boundary would have to contain all of $I$, although the edge from that node starts strictly after $a$.
\end{enumerate}
Here and throughout we stop on a mismatch at the end of an edge as described above. A candidate discarded because we have already matched a deeper node is harmless. Any matched node at least as deep as the start of the desired piece is on or below the lower endpoint of its edge. With one candidate left, look it up directly. Use the deepest node remembered, initially the root.

There are $O(\log\log n)$ iterations. We precompute the choices of $I$ for each of the $2n$ lists and every possible sequence of outcomes. The decision trees have constant branching and depth $O(\log\log n)$, so this takes $n\cdot\polylog n$ time. For each round of lookups radix sort the $O(|S|\log n)$ records and $O(N)$ requests together by representation, depth and prefix key. These keys use $O(\log n)$ bits, so radix $2^\ell$ gives $O(N)$ time per round.

\subsection{Completing the algorithm}

We obtained at most $16$ sampled entries for each $e\notin S$, four from each search. For all but $O(N/L)$ entries $e$, the rank of one of these entries in the sample sorted according to $X+Y$ is within $3L^2$ of the desired rank. As in Section~\ref{sec:soft}, we perform a binary search within $3L^2$ positions of each estimate and check the resulting bucket. If all estimates fail, we search the entire sample. These searches take $O(N\log\log n)+O((N/L)\log n)$ time. Sorting the buckets takes another $O(N\log\log n)$ time, as each contains at most $L^5$ elements.

We check every bucket assignment by comparing the entry to the two boundaries of the bucket, whenever present. Both the sample and the individual buckets are sorted using comparisons between elements of $X+Y$. Thus even a wrong basis or a collision between prefixes cannot cause an incorrect answer. We revert to ordinary comparison sorting if an operation fails or a stated size or time bound is exceeded. For example, we stop if a proposed trie split has an empty part or if we exceed the time allotted to solving the systems.

By a union bound, the running time is $O(n^2\log\log n)$ with probability $1-O(n^{-5})$. As it is always $O(n^2\log n)$, it is also $O(n^2\log\log n)$ in expectation. This completes the proof of Theorem~\ref{thm:main}.

\section{Concluding remarks}

How large is the constant $C$ in Theorem~\ref{thm:main}? In Claim~\ref{cl:net} we use $\ceil{5/(2\delta)}$ rounds, each of which may double the number of summands. Thus, for $\delta=1/1000$, we can take $C=2^{2502}$. The bound on the running time is also of asymptotic interest only. Already in Claim~\ref{cl:enforce} we use the fact that $n^{1/2000}$ eventually dominates $(\log n)^{37}$.

Only $O(n\log n)$ comparisons may involve more than four summands on either side. In fact, for any fixed $c>0$, choosing $L$ to be a sufficiently large power of $\ell$ makes the time spent up to and including the last comparison of differences or of longer sums $O(n^2/\log^c n)$, since this time is $O((N/L^4+n)\log^2 n)+\widetilde O(n^{1.9})$. All subsequent comparisons of input numbers are between two elements of $X+Y$.

Can we use only the two types of comparisons of Kane, Lovett and Moran~\cite{KLM19}? Can we obtain an $o(n^2\log n)$-time algorithm using only comparisons between elements of $X+Y$? It would also be interesting to obtain a deterministic algorithm. The main question, of course, is whether $X+Y$ can be sorted in $O(n^2)$ time.

\clearpage
\appendix
\section{Satisfying most of the inequalities by least squares}\label{sec:least}

We prove Lemma~\ref{lem:least}. We are given a feasible system $Fz\ge\mathbf 1$ of $m$ linear inequalities in $q\le m$ variables and would like to find an integer vector satisfying all but at most $m/(2H)$ of them. All the computations in this appendix are on integers and rationals. We use $\|\cdot\|$ for the Euclidean norm of a vector and for the induced operator norm of a matrix.

\subsection{The algorithm}

Initially give each inequality weight $w_i=1$ and let $W$ be the diagonal matrix with diagonal $w$. In each iteration we find the vector $z$ minimizing
\[
                   \|\mathbf 1-WFz\|^2+\|z\|^2 .
\]
That is, we solve the system of linear equations $(I+F^TW^2F)z=F^TW\mathbf 1$. Denote the vector of errors by $r:=\mathbf 1-WFz$. The normal equations and the choice $z=0$ give
\begin{equation}\label{eq:normal}
             F^TWr=z \qquad\text{and}\qquad \|r\|^2+\|z\|^2\le m,
\end{equation}
respectively. In particular,
\begin{equation}\label{eq:progress}
          \sum_{i=1}^m r_i=r^T(r+WFz)=\|r\|^2+\|z\|^2.
\end{equation}

If $r_i\le1/2$ then $(Fz)_i\ge 1/(2w_i)$. Thus, we would like almost all the $r_i$'s to be at most $1/2$. To this end, we simply increase the weight of an inequality if its weighted value is too small and decrease it if its weighted value is too large. More precisely, for a power of two $\eta\in[1/(16\sqrt m),1/(8\sqrt m)]$, the update we would like to perform is
\[
                           w_i\gets w_i(1+\eta r_i).
\]
We will only need a rough approximation to $r_i$. We compute a dyadic $\widehat r_i$ with $0\le r_i-\widehat r_i\le 1/(1000H)$, using $O(\log n)$ bits. If at most $m/(2H)$ of the $\widehat r_i$'s are larger than $1/3$, we stop. Indeed, all the other $r_i$'s are then at most $1/2$. Otherwise, we perform the above update using $\widehat r_i$ instead of $r_i$. In particular, each multiplier is in $[1/2,2]$.

\subsection{Bounding the number of iterations}\label{sec:iterations}

Start each trial with all weights equal to one. Let $B$ be a guess for $b(F)$ and set $R:=2^B$. We try $B=\ell,2\ell,4\ell,\ldots$, skipping a trial if an entry of $F$ exceeds $R$ in absolute value. We allow
\[
                          T:=\ceil{512 BH/\eta}
\]
iterations per trial. As $D(F)$ bounds the absolute values of the entries of $F$, a trial with $B\ge b(F)$ is never skipped. We claim that in such a trial the algorithm stops within $T$ iterations and no weight ever exceeds $R^6$.

We first prove the upper bound on the weights. Let $z^*$ be a solution of $Fz^*\ge\mathbf 1$ with $\|z^*\|_\infty\le qD(F)\le R$, and denote $x:=Fz^*$. As $1\le x_i\le R^3$, it suffices to bound $\sum_iw_ix_i$, which is initially at most $R^4$. In one iteration this sum increases by at most
\[
                  \eta r^TWx=\eta (z^*)^T F^TWr=\eta(z^*)^Tz
                                   \le\eta R^2,
\]
as $x$ is positive, $\widehat r_i\le r_i$ and $\|z^*\|\|z\|\le \sqrt q R\sqrt m\le R^2$ by~\eqref{eq:normal}. Thus, every weight is at most $R^4+T\eta R^2\le R^6$, for sufficiently large $n$.

On the other hand, the product of the weights increases quite rapidly. Indeed, whenever we perform an update we have $\|r\|^2\ge m/(18H)$. Using $\ln(1+a)\ge a-a^2$ for $|a|\le 1/2$, and the fact that the derivative of $\ln$ is at most two on $[1/2,2]$, the increase in $\sum_i\ln w_i$ is
\[
  \sum_i\ln(1+\eta\widehat r_i)
    \ \ge\ \eta\sum_i r_i-\eta^2\|r\|^2-\frac{2\eta m}{1000H}
    \ \ge\ \frac{\eta m}{32H},
\]
where the last inequality follows from~\eqref{eq:progress}. As $T\eta m/(32H)\ge 16Bm>6m\ln R\ge\sum_i\ln w_i$, we cannot perform $T$ updates.

If we did not stop within $T$ iterations, or if a final weight exceeds $R^6$, we double $B$ and try again. Otherwise, for all but at most $m/(2H)$ rows we have $(Fz)_i\ge1/(2R^6)$. We return an integer vector $u$ with $\|u-R^{10}z\|_\infty\le 1$. The rounding changes each left hand side by at most $qR\le R^2$, while the above lower bound becomes $R^4/2$. Thus the returned vector satisfies the required number of inequalities even if our guess for $B$ was too small. Each coordinate has $O(B)$ bits by~\eqref{eq:normal}.

\subsection{How accurately do we have to solve the linear systems?}

We have $T=O(H\sqrt m B)$ iterations. We can afford a constant number of matrix multiplications per iteration, provided that we use only $\widetilde O(1)$ bits per entry on average. Solving the normal equations from scratch each time with $B$ bits of precision would cost us an extra factor of $B$.

What do we need from a solution? During the iterations we only need the $m$ numbers $\widehat r_i$, each to $O(\log n)$ bits of accuracy. We need an accurate value of $z$ only once, when we stop. Let $P$ be the orthogonal projection matrix onto the column space of $M=\binom{WF}{I}$. By the definition of $z$,
\[
                         P\binom{\mathbf 1}{0}=\binom{\mathbf 1-r}{z}.
\]
Say that we know a matrix to $a$ bits of accuracy if the error in operator norm is at most $2^{-a}$. Knowing $P$ to $a_0:=30\ell$ bits suffices for one iteration. Indeed, the error in each coordinate of the product is at most $\sqrt m\,2^{-a_0}$. Subtract $m2^{-a_0}$ from each computed residual and round down to a multiple of $2^{-a_0}$. This gives $0\le r_i-\widehat r_i\le(2m+1)2^{-a_0}\le 1/(1000H)$.

In particular, we take as the weights in each iteration the \emph{exact products of the rounded multipliers} $1+\eta\widehat r_i$ chosen in the preceding iterations. The analysis of Section~\ref{sec:iterations} applies to precisely these weights. There is no requirement that two different approximations to $P$ give the same rounded multiplier.

\paragraph{Changing the weights.}
Between consecutive iterations we multiply the rows of $M$ by factors in $[1/2,2]$. Suppose that $P$ projects orthogonally onto $E$ and that $D$ is a diagonal matrix with diagonal entries in $[1/s,s]$, where $s=2^h$ and $h\ge0$. We want the orthogonal projection onto $DE$. Put
\[
             A(P):=I-P+PD^2P,\qquad Q(P):=DP A(P)^{-1}PD.
\]
The matrix $A(P)$ acts as the identity on $E^\perp$ and as $PD^2P$ on $E$. Its eigenvalues are in $[s^{-2},s^2]$. The matrix $Q(P)$ is symmetric, has image in $DE$ and satisfies $Q(P)Dx=Dx$ for all $x\in E$. Thus it is the desired projection.

How many bits do we lose in passing from $P$ to $Q(P)$? Suppose $\widehat P$ is symmetric and $\|\widehat P-P\|\le\epsilon\le 1/(8s^4)$. As $\|\widehat P\|\le 2$,
\[
 \|A(\widehat P)-A(P)\|
 \le \epsilon+s^2\epsilon(\|\widehat P\|+\|P\|)
 \le 4s^2\epsilon\le 1/(2s^2).
\]
Thus $A(\widehat P)$ is positive definite and $\|A(\widehat P)^{-1}\|\le2s^2$. Using $U^{-1}-V^{-1}=U^{-1}(V-U)V^{-1}$ gives
\[
                  \|A(\widehat P)^{-1}-A(P)^{-1}\|\le8s^6\epsilon .
\]
Changing first the inverse and then the two copies of $P$ outside it, we get
\[
 \|Q(\widehat P)-Q(P)\|
 \le s^2\left(8s^6\epsilon+2s^2(\|\widehat P\|+\|P\|)\epsilon\right)
 \le 16s^8\epsilon .
\]

Consequently, to get $a$ bits of accuracy in the new projection, it suffices to have $a+8h+6$ bits in the old one. This leaves at most $2^{-a}/4$ error from the old projection. Compute the inverse of $A(\widehat P)$ to $a+2h+4$ bits, contributing at most another $2^{-a}/4$, since $\|D\widehat P\|\le 2s$. Use exact dyadic products and round the result symmetrically. Keeping $a+\ceil{\log(2m)}+2$ fractional bits per entry suffices as the matrix has order at most $2m$. By Claim~\ref{cl:inverse} below this takes $\widetilde O(m^{2.4}(a+h))$ time for $a\ge1$, when the entries of $D$ have $\widetilde O(a+h)$ bits. The inversion algorithm uses extra working bits on the \emph{given} matrix $A(\widehat P)$. It does not require any additional bits of $P$.

\newpage
\subsection{Computing all the projections}

Using the preceding calculation $T$ times in succession, losing a constant number of bits each time, would require us to work with $\Theta(T)$ bits for half the iterations. We can do better as we can go directly from the beginning of any interval of iterations to its end once we know the multipliers used in that interval.

Round $T$ up to a power of two. After stopping, take all subsequent multipliers to be one. At the beginning of an interval of $b$ iterations we keep the projection to
\[
                              a(b):=a_0+64b
\]
bits of accuracy. For $b=1$ perform the iteration. Otherwise keep a copy of the projection and perform the first half recursively. Pass to this call the same projection rounded symmetrically to $a(b/2)+\ceil{\log(2m)}+2$ fractional bits per entry. The resulting error, including the initial $2^{-a(b)}$ error, is at most $2^{-a(b/2)}$. We now have the multipliers used in the first half. Multiply them for each row, using a balanced tree of multiplications. The products have $O(b\log n)$ bits and computing them takes $\widetilde O(mb)$ time.

Use these products as the first $m$ entries of $D$ and ones for the remaining entries. Compute the projection at the midpoint directly from the saved projection, with $h\le b$ and $a=a(b/2)$. This is possible as $a(b)-a(b/2)=32b\ge8h+6$. Now perform the second half recursively. In particular, the errors introduced in the first half affect the choice of $D$, but the entries of $D$ used at the midpoint are exact. The work done at an interval of length $b$, excluding the two recursive calls, is $\widetilde O(m^{2.4}b)$. The lengths sum to $T$ at each of the $O(\log T)=O(\log n)$ levels, giving a total of $\widetilde O(m^{2.4}T)$.

\paragraph{The first and last projections.}
Initially $M=\binom{F}{I}$. We compute $P=M(M^TM)^{-1}M^T$ to $a(T)$ bits. First round the entries of $F$ to $a(T)+\ceil{\log m}+4$ fractional bits, obtaining a matrix $\widehat M$ in place of $M$. How much does this affect the projection? Denote the new projection by $\widehat P$. For any unit vector $Mx$ in the column space of $M$ we have $\|x\|\le1$ due to the identity block. Hence its distance from the column space of $\widehat M$ is at most $\|Mx-\widehat Mx\|\le\|M-\widehat M\|$. The same holds with $M,\widehat M$ interchanged. Thus
\[
 \|P-\widehat P\|\le\|(I-\widehat P)P\|+\|\widehat P(I-P)\|
        \le 2\|M-\widehat M\|\le 2^{-a(T)}/8 .
\]
The eigenvalues of $\widehat M^T\widehat M$ are between $1$ and $R^6$, as $\|\widehat M\|\le 1+m(R+1)$. Compute its inverse to $a(T)+6B+4$ bits of accuracy and round the resulting projection as above. This takes $\widetilde O(m^{2.4}T+s(F))$ time, including reading and rounding $F$.

At termination multiply all the factors for each row to check the final weights. Starting once more with the initial projection, use these products and $h=T$ to compute the final projection to $a_0+10B$ bits. Indeed, $a(T)\ge a_0+10B+8T+6$. This gives $z$ to within $1/(4R^{10})$ per coordinate. Multiply by $R^{10}$ and round to the nearest integer.

The total time per trial is $\widetilde O(Hm^{2.9}B+s(F))$. The guesses for $B$ double and the last one is at most $2b(F)$. As $b(F)$ is polynomial in $n$ by Hadamard's bound after clearing denominators, there are $O(\log n)$ trials. Summing the bounds proves Lemma~\ref{lem:least}, subject to the matrix calculation below.

\subsection{Matrix operations}

We give the details of the bit bound for matrix inversion. We use two standard arithmetic results. Integers of $u$ bits each can be multiplied in $\widetilde O(u)$ time~\cite{SS71}, and there is a fixed bilinear algorithm over the rationals for matrix multiplication with exponent less than $2.4$~\cite{CW90}. Thus two matrices of order $d$ whose entries are dyadic rationals with $u$ bits each can be multiplied exactly in $\widetilde O(d^{2.4}u)$ time. Indeed, put all entries on the same binary grid and clear the fixed denominators in the bilinear algorithm. Each level of recursion adds only $O(1)$ bits, apart from doubling the length once at the scalar products. All bit lengths here are polynomial in $n$.

Division of $u$-bit integers with remainder also takes $\widetilde O(u)$ time. Normalize the divisor to $1/2\le x\le1$ and start with $y=1$. The iteration $y\gets y(2-xy)$ squares $1-xy$. Rounding $y$ down to $4u+10$ fractional bits adds at most $2^{-4u-10}$ to this error. While the error is at least $2^{-2u-4}$, it therefore decreases to at most twice its square. After the first step it is at most $1/4+2^{-4u-10}$, so $O(\log(2u))$ iterations suffice to get below $2^{-2u-4}$. Undoing the normalization and multiplying by the dividend gives the quotient to within one, which suffices as we can check the remainder.

\newpage
\begin{claim}\label{cl:inverse}
Let $X$ be a symmetric positive definite matrix of order $d\le 2m$ with eigenvalues in $[2^{-h},2^h]$. Given its entries as dyadic rationals of $\widetilde O(a+h)$ bits each, we can compute a symmetric approximation to $X^{-1}$ with error at most $2^{-a}$ in operator norm in $\widetilde O(d^{2.4}(a+h))$ time, for integers $a\ge1$ and $h\ge0$.
\end{claim}
\begin{proof}
Split the indices into two nearly equal parts and write
\[
 X=\begin{pmatrix}A&C\\C^T&J\end{pmatrix},\quad
 U=A^{-1},\quad Y=J-C^TUC,\quad V=Y^{-1},\quad
 L(U)=\begin{pmatrix}I&-UC\\0&I\end{pmatrix}.
\]
Block elimination gives
\[
             X^{-1}= L(U)\begin{pmatrix}U&0\\0&V\end{pmatrix}L(U)^T.
\]
The eigenvalue bounds on $X$ hold also for $A$ and $Y$, as $A$ is a principal submatrix of $X$ and $Y^{-1}$ is a principal submatrix of $X^{-1}$.

Recursively compute $\widehat U$ and then, using $\widehat U$ to form the second matrix, compute $\widehat V$. At a leaf compute the reciprocal by integer division. Round symmetrically to $b$ fractional bits only at the leaves, when forming the input to the second call, and when returning the displayed product. All intermediate products and sums are exact. Each rounding introduces error at most $\gamma:=d2^{-b}$ in operator norm.

Let $g=\ceil{\log d}$, $\Lambda=2^{h+g+1}$ and $K=64\Lambda^8$. Choose $b$ at least the number of fractional bits of the input and large enough that
\[
                       (3K)^g\gamma\le 2^{-a-4}\Lambda^{-4}.
\]
This requires only $\widetilde O(a+h)$ bits. We show by induction that a call at depth $j$ on a matrix with eigenvalues in $[2^{-h-j},2^{h+j}]$ returns its inverse with error at most $(3K)^{g-j}\gamma$. This holds at a leaf. Suppose now that the first recursive call has error $e_1=\|\widehat U-U\|$. The input $\widehat Y$ to the second call satisfies
\[
                   \|\widehat Y-Y\|\le \Lambda^2 e_1+\gamma\le 1/(2\Lambda)
\]
by induction, since $\|C\|\le \Lambda$. Thus its eigenvalues are within the required bounds at depth $j+1$. If the second call has error $e_2$ in inverting \emph{its own input} $\widehat Y$, then
\[
          \|\widehat V-V\|\le e_2+\|\widehat Y^{-1}\|\|\widehat Y-Y\|\|Y^{-1}\|
                    \le e_2+\Lambda^2(\Lambda^2e_1+\gamma).
\]
Both outside factors in the formula for $X^{-1}$ have norm at most $3\Lambda^2$ before and after approximation and each changes by at most $\Lambda e_1$. The middle factor has norm at most $2\Lambda$ and changes by at most $e_1+e_2+\Lambda^2(\Lambda^2e_1+\gamma)$. Replacing one factor at a time and rounding the result gives error at most
\[
 12\Lambda^4e_1+9\Lambda^4\big(e_1+e_2+\Lambda^2(\Lambda^2e_1+\gamma)\big)+\gamma
      \le K(e_1+e_2+\gamma)\le(3K)^{g-j}\gamma.
\]
This proves the induction and gives the desired accuracy at the root. All intermediate entries have $O(b+h+\log(2d))$ bits, as we perform only a constant number of products between roundings. There are at most $2^j$ calls of order at most $\ceil{d/2^j}$ at depth $j$, each using a constant number of matrix multiplications. Summing the costs over the recursion proves the claim.
\end{proof}


\begin{thebibliography}{KKZZ19}
\small
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem[CW90]{CW90} Don Coppersmith and Shmuel Winograd. Matrix multiplication via arithmetic progressions. \emph{Journal of Symbolic Computation}, 9(3):251--280, 1990.
\bibitem[Fre76]{Fre76} Michael L. Fredman. How good is the information theory bound in sorting? \emph{Theoretical Computer Science}, 1(4):355--361, 1976.
\bibitem[KKZZ19]{KKZZ19} Haim Kaplan, L\'aszl\'o Kozma, Or Zamir, and Uri Zwick. \href{https://doi.org/10.4230/OASIcs.SOSA.2019.5}{Selection from heaps, row-sorted matrices, and $X+Y$ using soft heaps.} In \emph{SOSA}, pages 5:1--5:21, 2019.
\bibitem[KLM19]{KLM19} Daniel M. Kane, Shachar Lovett, and Shay Moran. \href{https://doi.org/10.1145/3285953}{Near-optimal linear decision trees for $k$-SUM and related problems}. \emph{Journal of the ACM}, 66(3):16:1--16:18, 2019.
\bibitem[Lam92]{Lam92} Jean-Luc Lambert. Sorting the sums $(x_i+y_j)$ in $O(n^2)$ comparisons. \emph{Theoretical Computer Science}, 103(1):137--141, 1992.
\bibitem[SS71]{SS71} Arnold Sch\"onhage and Volker Strassen. Schnelle Multiplikation gro{\ss}er Zahlen. \emph{Computing}, 7:281--292, 1971.
\bibitem[SS95]{SS95} William L. Steiger and Ileana Streinu. A pseudo-algorithmic separation of lines from pseudo-lines. \emph{Information Processing Letters}, 53(5):295--299, 1995.
\bibitem[TOPP]{TOPP} The Open Problems Project. \href{https://topp.openproblem.net/p41}{Problem 41: Sorting $X+Y$ (pairwise sums)}.
\end{thebibliography}
\end{document}